\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,enumitem}
\usepackage[left=28mm,right=28mm,top=25.5mm,bottom=26mm,headheight=15pt,headsep=7mm,footskip=13mm]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{link}{HTML}{18516A}
\usepackage[pdfencoding=auto,colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link]{hyperref}
\hypersetup{pdftitle={Stability of substitution coverage under language extension in K3 and LP},pdfauthor={Luca Pezzullo},pdfkeywords={many-valued logic, interderivability, substitution, language extension, antichains, extremal combinatorics},pdfsubject={Many-valued logic and extremal set theory}}
\fancypagestyle{opening}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=1.95em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\K}{\mathrm{K}_3}
\newcommand{\LP}{\mathrm{LP}}
\newcommand{\io}{\preceq}
\newcommand{\nio}{\npreceq}
\newcommand{\Pos}{\mathcal P}
\newcommand{\Neg}{\mathcal N}
\newcommand{\one}{\mathbf 1}

\newcommand{\G}{\Gamma}
\newcommand{\LL}{\mathsf L}
\newcommand{\II}{\mathsf I}
\newcommand{\CC}{\mathsf C}
\newcommand{\GG}{\mathsf G}
\newcommand{\QQ}{\mathcal Q}
\newcommand{\ph}{\varphi}

\newcommand{\dn}{\mathord{\downarrow}}

\newcommand{\rk}{\operatorname{rk}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\numberwithin{equation}{section}
\begin{document}
\thispagestyle{opening}
\begin{center}
{\LARGE\bfseries Stability of substitution coverage under\\[2pt] language extension in $\K$ and $\LP$\par}
\vspace{11pt}
{\large Luca Pezzullo\par}
\vspace{3pt}
University of Padova, Italy\\
\href{mailto:luca.pezzullo@unipd.it}{\texttt{luca.pezzullo@unipd.it}}\\[3pt]
December 23, 2026
\end{center}
\vspace{3pt}
{\small\noindent\textit{Preface on the use of AI.} This work was developed with extensive use of OpenAI ChatGPT. The AI contributed to the mathematical constructions, the development and internal checking of the proofs, and the design, implementation and execution of finite tests. It also contributed to the drafting, translation and revision of the manuscript.\par}
\medskip
\begin{quotation}\small
\noindent\textbf{Abstract.} A context in strong Kleene logic or the Logic of Paradox may realize every intermediate target by interderivable substitutions and lose this property when fresh atoms become available to all substitutions. We study how many atoms can be needed to witness the first failure. For a family of monotone Boolean response functions, two obstructions in a signed graph characterize unbounded delay. Among families of arity $b$ with finite delay, the maximum is $b\log_3\varphi+\frac12\log_3 b+O(1)$ if the original endpoints are retained, and $b\log_2\varphi+O(1)$ if the classes are recomputed, where $\varphi$ is the golden ratio. We characterize all sequences within bounded additive distance of these maxima by counting leaves of specified signed types in clause trees. The permitted types are determined by local tests on minimal supports. The three conventions obtained by varying the endpoint and response restrictions give strictly nested classes of near maximizers, even for acyclic graphs. They agree for inclusion-maximal families of finite index.
\end{quotation}
{\small\noindent\textit{2020 Mathematics Subject Classification.} Primary 03B50. Secondary 03B53, 06A07, 05D05.\par
\par}

\section{The first failure of coverage}

In strong Kleene logic the formulas $p$ and $p\vee(d\wedge\neg d)$ agree on designation. Their negations disagree at $p=0$, $d=1/2$. Suppose several positions of a context admit such replacements, each over its own vocabulary. A single choice must work at all valuations. We say that the context has \emph{coverage} if every target between its attainable endpoints can be realized. Adding atoms to all vocabularies gives the replacements more freedom, but also gives the targets more freedom. For how many successive extensions can the second effect go undetected?

We allow arbitrary finite initial vocabularies and fix the family $\G$ of possible local responses of a context with $b\ge1$ substitution positions. The index $\rho_q(\G)$ is the supremum of the first finite failure levels, with zero included. Here $q=3$ denotes fixed endpoints and $q=2$ denotes recomputation of the classes. The latter has a strict variant, denoted by $2,s$ in subscripts. Section~\ref{sec:logic} gives precise definitions. The number of truth values is three throughout.

\subsection{Results}
Write $M_b(q)$ for the largest finite index at arity $b$ under the convention in question. Set
\[
 \ph=(1+\sqrt5)/2,\qquad
 f_q(b)=b\log_q\ph+\tfrac{\delta_q}{2}\log_q b,\qquad
 \delta_3=1,\quad \delta_2=0.
\]
Use the numerical base $2$ for either recomputation convention. All results hold for both logics, observing either the exact value or designation.

\begin{theorem}\label{th:main}
For every nonempty family of nonconstant monotone Boolean responses, the index is finite precisely when neither obstruction of Definition~\ref{def:forbidden} occurs. In each convention
\[
                      M_b(q)=f_q(b)+O(1).
\]
For every sequence of finite-index families $\G_b$ of arities tending to infinity,
\begin{equation}\label{eq:class}
 M_b(q)-\rho_q(\G_b)=O(1)
 \quad\Longleftrightarrow\quad
 \liminf_{b\to\infty}\frac{\GG_q(\G_b)}{\ph^b}>0.
\end{equation}
Given the arity and complete lists of both kinds of minimal supports, the quantity $\GG_q$ of Definition~\ref{def:eligible} is computable in time polynomial in $b$ and the list length.
\end{theorem}

The right side counts leaves of a single signed type in a tree of clauses. A local test selects the types that can delay failure. The sign matters. For example, a family built entirely from conjunctions and disjunctions can have order $\ph^b$ leaves of the same type and still fail the test for every type.

\begin{theorem}\label{th:sep}
Let $\QQ_q$ denote the class on the left of \eqref{eq:class}. Then
\[
             \QQ_{2,s}\subsetneq\QQ_2\subsetneq\QQ_3.
\]
Both inclusions remain strict for acyclic signed graphs. For inclusion-maximal families of finite index the three classes agree.
\end{theorem}

The distinction between the last two classes already appears in the response $d'\vee(c\wedge y)$. A negative request can force $y=0$ when $c=1$, yet setting $d'=1$ bypasses this constraint. The pair $\{c,y\}$ can be used at fixed endpoints. It cannot become a new pair by fixing another position to one. Section~\ref{sec:examples} turns this difference into an asymptotic separation.

For maximal families we also compare the additive deficits by absolute constants. For acyclic graphs we bound the size of the original vocabulary needed to compute the exact index. The test in \eqref{eq:class} concerns sequences. It does not purport to return the exact index at any given arity.

\paragraph{Relation to previous work.}
The profile formulation and the complexity of coverage at a fixed vocabulary were studied in \cite{logic}. The extremal problems of \cite{fib,stability} count indispensable clauses in substitution conflicts. The parameter here counts common atoms. Converting a proof tree to a short list of atoms while preserving all required comparisons is a separate problem. Conversely, a large tree has to be realized in a context that covers \emph{every} target at all earlier levels. We give the arguments needed for both steps.

Regular ternary functions and their circuit representations are discussed in \cite{hazard}. Finite test structures for admissibility appear in \cite{dual}. Here the substitution classes and the visibility of individual variables are prescribed. The target quantifier is related to restricted quantified constraints \cite{chen}, and the signed graph to dependencies between minimally infeasible partial assignments \cite{agg}. Our graph retains the signs and the supplying functions. These extra data enter both the finiteness criterion and the distinction between the two recomputation conventions.

\paragraph{Proof outline.}
Sections~\ref{sec:logic}--\ref{sec:inf} reduce the problem to signed clauses and exhibit unbounded delay. Sections~\ref{sec:count}--\ref{sec:code} prove the sharp upper estimate by encoding a forest in a single rank of a product order. Section~\ref{sec:lower} constructs the lower bounds. Sections~\ref{sec:cut}--\ref{sec:binary} prove necessity in \eqref{eq:class} by reusing coordinates after cutting the tree. The examples and consequences follow in Section~\ref{sec:examples}.

\section{Valuations, parameters and profiles}\label{sec:logic}

Let $V=\{0,u,1\}$ with $u=1/2$. Interpret $\wedge,\vee,\neg$ by minimum, maximum and $1-x$, with constants $0,1$. The information order has $u\io0$, $u\io1$ and incomparable $0,1$. Use its product order throughout. A tuple is total if it has no $u$. The designated sets in $\K$ and $\LP$ are $\{1\}$ and $\{u,1\}$ respectively. Interderivability means agreement on designation at every valuation.

\subsection{Endpoint choices}
On variables $Y$ let $m_v$ be the conjunction of the literals true at $v$, and put
\[
 D(A)=\bigvee_{v\in A}m_v,\qquad M_Y=\bigvee_{p\in Y}(p\wedge\neg p).
\]
Empty conjunctions and disjunctions are $1$ and $0$. Term functions are exactly the information-monotone functions Boolean on total tuples. Necessity follows from the operations. For sufficiency, let $T,Z$ be the inverse images of $1,0$. They are upsets and no point of one has a common refinement with a point of the other. The term $(D(T)\vee M_Y)\wedge\neg D(Z)$ works. Indeed $D(T)$ is one precisely on $T$ and zero precisely where there is no compatible member of $T$, and similarly for $Z$.

For a reference term $t$ in $\K$, interderivability fixes $T=t^{-1}(1)$. Zeros are compulsory on total tuples outside $T$ and possible exactly at tuples without a refinement in $T$. Thus the least and greatest elements of its class in the information order are
\[
                 \ell=t\vee M_Y,\qquad h=D(T).
\]
Where different they take the values $u,0$. Negating the endpoints for $\neg t$ in $\K$ gives those for $t$ in $\LP$, with values $u,1$ where different. Selecting $h$ on an upset and $\ell$ elsewhere gives all choices. For the converse use the upset of zeros in $\K$ or of ones in $\LP$. The choice bit is irrelevant where the endpoints agree.

Fix a finite set $X$, a term $C(z_1,\ldots,z_b;X)$ and reference terms $t_i$ over $Y_i\subseteq X$. Every occurrence of $z_i$ receives the same replacement. Observe the exact value in information order or the bit of value $1$ in $\K$ and of value $0$ in $\LP$, in the usual bit order. The latter bit in $\LP$ complements designation. Write $o$ for the observation. We use $v\nio w$ for the negation of the information comparison $v\io w$. Targets are terms $H$ satisfying
\[
      oC(\boldsymbol\ell)\le oH\le oC(\boldsymbol h)
\]
pointwise in the relevant order. Coverage means that every such observation $oH$ equals that of $C$ for some allowed replacements.

\subsection{Three conventions}
Add the same $k$ new atoms to $X$ and all $Y_i$. They occur in neither the original context nor the references. Their valuations are the parameters $s\in D_k=V^k$, with $D_0$ a singleton.
\begin{itemize}
\item With \emph{fixed endpoints}, the replacements must stay between the original endpoints extended by projection. Use these endpoints also for the targets.
\item With \emph{recomputation}, use the full interderivability classes on the enlarged vocabularies and their new endpoints for both replacements and targets.
\end{itemize}
In the second case the upper endpoint is unchanged, since the true set for the $\K$ construction is cylindrical. At a total parameter the original lower endpoint is unchanged too. At a partial parameter the lower endpoint in $\K$ is $t_i\vee u$, interpreted as a section, with the dual rule in $\LP$. The section is defined even when discussing $k=0$, by taking a partial parameter in one more variable.

For fixed endpoints use the original section as base. For recomputation use the partial section. Let $U\subset V^X$ consist of the base rows where the two output observations differ. At $v\in U$ let $g_v(a)$ be one when choosing upper endpoints on the coordinates with $a_i=1$ and lower endpoints elsewhere gives the upper output observation. It is zero otherwise. On an active row monotonicity of the term forces the output to be one of the two endpoint values. The $g_v$ are nonconstant monotone Boolean functions on $b$ bits. The lower output on an active row is $u$ and the upper one is determined. On comparable active rows the latter value is the same. Monotonicity then gives $g_v\le g_w$ if $v\io w$, and $U$ is convex, since any intermediate row retains both distinct outputs.

In recomputation put $F_v=\{i:v|_{Y_i}\text{ is total}\}$ and
\[
               h_v(a)=g_v(a\vee\one_{F_v}).
\]
Here $\one_F$ denotes the characteristic vector. This is the response at total parameters, since these positions have become rigid. Rows where $h_v$ is constant one disappear at total parameters. No new active row arises there. For fixed endpoints simply put $h_v=g_v$ and $F_v=\varnothing$.

We require $g_v\in\G$ on $U$. In \emph{ordinary} recomputation this is the only restriction on the responses. In \emph{strict} recomputation we require also $h_v\in\G$ whenever nonconstant. For each of these conventions, take the supremum of the first failure levels over the allowed contexts, adjoining zero and ignoring contexts that never fail. This defines $\rho_q(\G)$ with the strict variant written $\rho_{2,s}(\G)$. Failure persists by setting one extra atom to $1$ in a putative realization of the old target extended by projection. On other sections that target remains between the endpoints, since enlarging the class can only lower the lower endpoint and leaves the upper one fixed.

\begin{lemma}\label{lem:profile}
On the active part of $U\times D_k$, targets correspond exactly to upsets. To realize an upset one must assign bits giving its indicator under the response of each active point, subject to
\begin{equation}\label{eq:proj}
   a_i(v,s)\le a_i(w,t)
   \quad\text{if}\quad vR_i w,\quad s\io t,
   \qquad vR_iw\ \Longleftrightarrow\ v|_{Y_i}\io w|_{Y_i}.
\end{equation}
These conditions suffice.
\end{lemma}
\begin{proof}
A target attaining the determined upper observation must still attain it on active refinements. Conversely choose the actual upper output on the global upward closure of the prescribed upset and the lower output elsewhere. The result is information-monotone and Boolean on total valuations, hence a term function. It agrees with the prescribed observation also off the active part. The endpoint description gives \eqref{eq:proj}. In the reverse direction close the prescribed ones upwards on each projected product. No prescribed zero changes. The resulting choices are term functions by the same description.
\end{proof}

\subsection{A test independent of the number of atoms}
Use positive and negative copies of every $v\in U$. Require response one under $g_v$ on the positive copy, and response zero on the negative one under $h_v$ if nonconstant, under $g_v$ otherwise. Impose only
\begin{equation}\label{eq:pair}
             a_i(+v)\le a_i(-w)\quad(vR_iw,\ v\nio w).
\end{equation}

\begin{lemma}\label{lem:test}
Coverage holds at all levels if and only if this system is satisfiable. Otherwise a failure occurs by level $|U|+1$.
\end{lemma}
\begin{proof}
Given a solution, propagate the ones of the positive copies from the requested positive points by \eqref{eq:proj}. The actual positive response dominates the base response. If a negative received a bit forbidden by its negative copy, \eqref{eq:pair} would force the source row to precede the negative row globally. The parameter comparison would contradict the upset condition. The actual negative response is bounded above by the one used for its copy.

Conversely give $+v$ a parameter with one in coordinate $v$ and $u$ elsewhere. Give $-w$ ones exactly in coordinates $v\nio w$ and $u$ elsewhere. For recomputation add a coordinate $u$ throughout and replace all $u$ by zero in each negative parameter requiring the total section. Positive-to-negative comparisons are unchanged. The upward closure of the positive points misses the negative points, and realizing it gives a solution of \eqref{eq:pair}.
\end{proof}

\section{Signed clauses and proof trees}\label{sec:clauses}
For a response $g$ let $\Pos(g)$ be the minimal sets of inputs whose zeros force zero, and $\Neg(g)$ the minimal sets whose ones force one. The requirements $g=1$ and $g=0$ amount respectively to all clauses
\[
  \bigvee_{i\in S}a_i\quad(S\in\Pos(g)),\qquad
  \bigvee_{i\in T}\neg a_i\quad(T\in\Neg(g)).
\]
Write $+i$ and $-i$ for the corresponding types and $\bar x$ for the opposite of a type. We distinguish a signed clause from its unsigned support when necessary. In the graph on the $2b$ types put $\bar x\to y$ for all ordered pairs of distinct members $x,y$ of the same clause of a response in $\G$. Write $[x]$ for a strongly connected component. A pair is recurrent if $[\bar x]=[y]$. This is symmetric since opposition reverses arcs.

\begin{definition}\label{def:forbidden}
The two obstructions are as follows.
\begin{description}[leftmargin=2em]
\item[$\LL$] A clause of length at least three contains a recurrent pair.
\item[$\II$] Some $f\le g$ in $\G$, possibly equal, supply recurrent binary clauses $S\in\Pos(f)$ and $T\in\Neg(g)$ with $S\cap T\ne\varnothing$.
\end{description}
\end{definition}

Every negative support after recomputation is minimal among $T\setminus F_v$ for $T\in\Neg(g_v)$. Thus it is contained in an original support and, in the absence of $\LL$, a recurrent binary support was already binary. Call a negative clause \emph{new} if its support $T$ satisfies $g_v(\one_T)=0$. Otherwise it is minimal already for $g_v$ and we call it ordinary. In recomputation an ordinary negative occurrence can always be used at a partial parameter. A new one must be used at a total parameter.

An \emph{admissible tree} is a finite bipartite tree with at least one edge. Vertices have alternating signs. Edges have colors from $[b]=\{1,\ldots,b\}$, distinct at each vertex. The incident colors at a vertex are contained in a support of the corresponding sign from $\G$. We call the resulting signed set its clause, allowing deletion of positions. A vertex other than a recurrent binary vertex is \emph{exceptional}.

\begin{lemma}\label{lem:tree}
Assume $\LL$ is absent. If the two-copy system is inconsistent, either a subsystem of recurrent binary clauses and comparisons alone is inconsistent, or there is an admissible tree of occurrences of actual local clauses. Each edge of color $i$ joins $+v$ to $-w$ with $vR_iw$, $v\nio w$.
\end{lemma}
\begin{proof}
Propagate units, using each clause as a rule deriving a literal from the opposites of all other literals. If opposite literals are derived, expand both derivations, duplicating occurrences as needed. On a given copy all local clauses have the same sign. The comparison clauses have the opposite sign on each copy. Thus along every branch local rules alternate with comparisons, and the final two conclusions also come from one rule of each kind. Comparisons are unary rules, including in the contrapositive direction. Suppressing them yields the asserted tree. Every position in a local clause is matched exactly once. A fully falsified clause also gives such opposite derivations.

If propagation stops consistently, each remaining clause has at least two literals. In the component order take a source $A$. If $A\ne\bar A$, set the literals of types in $A$ false and those in $\bar A$ true, on the unassigned variables. Every clause containing a type in $A$ has all other types in $\bar A$, since all their opposites point into $A$. For comparisons the corresponding arcs are identities. Thus all affected clauses disappear. Remove the two components and repeat. If $A=\bar A$, it is also a sink. All touching clauses are internal and binary. Even a binary remnant of a longer local clause is excluded by absence of $\LL$. Hence only original recurrent binaries and comparisons remain there. Solve this block or obtain the claimed inconsistent subsystem. If all blocks could be solved, the initial system would be consistent.
\end{proof}

\paragraph{Encoding a contradiction.}
It suffices to assign parameters to the occurrences, respecting the required sections, so that every tree edge goes upwards from positive to negative and
\begin{equation}\label{eq:avoid}
    v\io w\quad\Longrightarrow\quad
    s(+v)\nio s(-w)
\end{equation}
for every pair of opposite occurrences. Indeed the upward closure of the positive points misses all negative ones. A realizing assignment would have to help each positive vertex with a one and each negative vertex with a zero. No edge can help both ends. There are fewer edges than vertices. Occurrences of a row may use different parameters.

\subsection{Realizing rows by terms}\label{sec:activation}
We give a common construction for the lower bounds. Suppose a convex set $D'$ of base rows has monotone labels $g_v\in\G$. Two extra coordinates have values $p=0$, $d_0=u$ there. Every input sees $p$, its reference term. Visibility of the guard $d_0$ will be specified separately. For fixed endpoints we always arrange that every local projection is partial. For recomputation an originally total projection becomes rigid on total parameters.

For each row $w$ let $\Delta_w$ be the disjunction over external atoms $a$ of $a,\neg a,a\vee\neg a$ according as $w(a)=0,1,u$. It is one precisely outside $\dn w$. Express $g_v$ by a positive formula $G_v$ in the negated slots $\neg z_i$. In $\K$ use
\begin{equation}\label{eq:activate}
 d_0\vee\neg d_0\vee
 \bigwedge_{w\in\max D'}\Delta_w
 \vee\bigvee_{v\in D'}(m_v\wedge G_v).
\end{equation}
On the base section over $D'$ the slot endpoints are $u,0$. The monomials attaining one at a row come from its predecessors, so the labels give the desired response. Outside $\dn D'$ the output is one. On $\dn D'\setminus D'$ convexity prevents any $m_v$ from attaining one and the guard gives $u$. This also rules out additional active rows on the total section. The active observations on $D'$ distinguish $u,1$.

For $\LP$ let $J$ replace $p$ by $\neg p$ in external variables. Use $\neg(JC)(\neg\boldsymbol z;X)$ and transform each substitution and target $t$ into $\neg(Jt)$. This involution preserves comparisons and totality, takes the reference back to $p$ as a function, and exchanges the two designation conventions with our orientation. It transports both observations.

\subsection{Auxiliary rows}\label{sec:aux}
In addition to principal rows we use isolated auxiliaries labelled by responses in $\G$. Hidden distinct Boolean addresses separate them globally, with one common address for all principal rows. On each input the intended auxiliary comparisons go from lower to upper rows. A lower row may also precede a principal maximum, and a principal minimum may precede an upper row. We will verify that the required comparisons really are projections.

For a counterexample request all lower rows positive and upper rows negative throughout. For coverage it suffices to solve with these prescribed signs for arbitrary principal requests. Intersect every bit on a lower row with its actual requested bit, and take their union on an upper row. These monotone changes preserve all comparisons and give the right responses, since the auxiliary rows remain flexible and their labels are nonconstant.

To force a zero on input $j$ at a lower row or a principal minimum, compare it in $j$ to a fresh upper row forced to have zero there. Dually use a fresh lower row to force a one at an upper row or principal maximum. Each forcing pair uses a response essential in $j$ on both rows. Compare the lower to the upper in every input except $j$. Their opposite requests force $j$ to be one below and zero above. Witnesses to essentiality, identical elsewhere, realize the pair. Every position of a minimal support is essential.

On a lower row with support $S\in\Pos(f)$, set bits outside $S$ to one and force zeros on positions discarded from $S$. This realizes the disjunction of the remaining bits, by minimality. Dually an upper row realizes a conjunction, using zeros outside and forced ones on discarded positions. For impossibility, the required clauses hold whatever the exterior bits.

\section{Two sources of unbounded delay}\label{sec:inf}
In this section all inputs see $d_0$, so all conventions agree on the witnesses. Write $\omega_k$ for the width of $D_k$ and $U_k$ for the number of its upsets. Both increase strictly. A largest antichain doubles by appending either total digit, and there are noncylindrical upsets in the next power.

\begin{proposition}\label{prop:inf}
For $\II$ there are contexts with coverage exactly when $n>\omega_k$, for every $n\ge2$. For $\LL$ there are contexts with coverage exactly when $n>U_k$, for every $n\ge2$.
\end{proposition}

\begin{proof}
We first describe two devices used in both constructions.

\emph{Paths.} Realize an arc $a\to b$ by reducing its supplying clause to $\bar a\vee b$ on a fresh auxiliary row. Consecutive rows alternate signs. Compare the lower to the upper on their common path position. The truth of a literal propagates along the path, since one below forces one above and zero above forces zero below. Within a recurrent component we can repeat a cycle to obtain at least five arcs. A signal can pass between any two parameters by evaluating an internal lower row at the common minimum, keeping the initial parameter before it and the final one after it. In the reversed parameter order an internal upper row at the common maximum works instead. To build solutions it suffices to make the successive signed literals uniformly true or uniformly false along a path. Consecutive contact bits then agree.

\emph{Projections.} On a common block of $u,1$ coordinates take principal minima and maxima and all intervening intervals. Every input except a special one sees that whole block. Only ordinary inputs have contacts with auxiliaries. An auxiliary touching a principal endpoint copies its block. Other lower rows have all $u$, other upper rows all ones. No required auxiliary comparison has both endpoints touching principals, by path length and the use of fresh forcing pairs. On each input contract the principals to one symbol and encode the resulting order by inclusive predecessor sets in a private block, writing one on predecessors and $u$ elsewhere. Principals share the symbol's code. A contact with a minimum or maximum selects just that endpoint by extremality. A possible extra comparison through the common symbol would require a contacted maximum to precede a contacted minimum, which never happens below. The private blocks are constant on the principals and preserve convexity. On the special input the principal projection is specified separately and isolated from auxiliaries.

\emph{Obstruction $\II$.} Write the two supports as $\{x,c\}\in\Pos(f)$, $\{c,y\}\in\Neg(g)$ with $f\le g$. Allow $x=y$. The arcs $-x\to+c\to-y$ are internal to one component. For $1\le i\le n$ put
\[
        v_i=(E_i,O),\qquad w_i=(B_i,E_i),
\]
where $O=u^n$, $E_i$ has a single one at $i$ and otherwise $u$, and $B_i$ a single $u$ at $i$ and otherwise ones. The strict endpoint comparisons are $v_i\prec w_j$ for $i\ne j$. Use $g$ on the maxima and $f$ elsewhere. Input $c$ sees none of this block. Force $x(v_1)=0$, $y(w_n)=1$. Link $w_i$ to $v_{i+1}$ by a path from $-y$ to $-x$, with the first lower row below $w_i$ in $y$ and the last upper row above $v_{i+1}$ in $x$.

Let $P_i,Q_i$ be the upsets of positive parameters at $v_i,w_i$. We have $P_i\subseteq Q_j$ for $i\ne j$. If $P_t\subseteq Q_t$, take the common bit $c$ to indicate $\bigcup_{i\le t}P_i$. Copy the requested sign on all other bits, except for $x(v_i)=0$ when $i\le t$ and $y(w_i)=1$ when $i\ge t$. These changes decrease bits only at minima and increase them only at maxima. With only $c$ true even $g$ is zero, and with only $c$ false even $f$ is one, by minimality. A modified positive minimum has $c=1$, and a modified negative maximum has $c=0$. Minimality again gives the right outputs. On paths with $i<t$ take all signed literals true, giving zero contact bits, and on the rest take them false, giving ones.

If every difference $P_i\setminus Q_i$ is nonempty, its representatives are pairwise incomparable. Conversely an antichain of size $n$ gives these differences by closing the corresponding positive minima upwards. With prescribed auxiliary signs, at the representative for $i$ a forced zero in $x(v_i)$ gives $c=1$ and hence $y(w_i)=0$. The paths transmit this to the next minimum, contradicting the last forced one. This proves the first assertion.

\emph{Obstruction $\LL$, positive sign.} Suppose $S\in\Pos(g)$ contains a recurrent pair $x,y$ and another position $z$. There is a return path $+y\leadsto-x$. Index the endpoints by pairs $i<j$ in $[n]$. Identify a block with its set of ones, using $u$ elsewhere. On distinct coordinates $A_{ij},T_i,H_i$ set
\[
 \begin{split}
 B_{ij}&=\{A_{ij}\}\cup\{A_{rs}:j\le r<s\le n\},\\
 v_{ij}&=B_{ij}\cup\{T_i,H_i\},\qquad
 w_{ij}=B_{ij}\cup\{T_i,T_j,H_j\}.
 \end{split}
\]
Keep isolated endpoints as well as all intervals. The only strict endpoint comparisons are $v_{jk}\prec w_{ij}$ for $i<j<k$, by the $H$ and $A$ coordinates. Give every principal row label $g$. The special input $z$ omits the $H$ coordinates. Among principal rows,
\begin{equation}\label{eq:shift}
        \{s:v_{ij}R_zs,\ v_{ij}\nio s\}=\{w_{ij}\}.
\end{equation}
Indeed, for a row below $w_{ab}$ the visible $T_i$ forces $i=a$ or $i=b$. In the latter case the row retains $H_b$ and hence lies above $v_{ij}$. In the former, $A_{ij}$ forces $j=b$. Since $T_j,H_j$ are present throughout the intervals below this maximum, the row is $w_{ij}$ itself. An isolated minimum can only see itself in the indicated direction among minima.

Order the pairs arbitrarily as $r=1,\ldots,m$. At minima force zero on $S\setminus\{x,y,z\}$, at maxima one on essential positions outside $S$. Thus a negative maximum requires $z=0$. Force $x(v_1)=y(v_m)=0$. Link each $v_r$ to $v_{r+1}$ by the return path, with upper rows above these minima on $y,x$ respectively.

If $P_t\subseteq Q_t$, set ones outside $S$ and zeros in $S\setminus\{x,y,z\}$ throughout the principal rows. Copy the sign on $x,y$ except for $x(v_r)=0$ for $r\le t$ and $y(v_r)=0$ for $r\ge t$. For $z$ close the positive requests at $v_t$ upwards on the projected product. Equation~\eqref{eq:shift} and the inclusion protect every negative. Paths before $t$ use true signed literals and the rest false. If every difference has a representative, $z$ cannot be used at the corresponding minimum there. The initial zero forces a one in $y$ and the path forces the next zero in $x$, contradicting the final zero in $y$. This includes $m=1$.

Now put $A_i'=\bigcup_{j>i}P_{ij}$. Then $A_j'\subseteq Q_{ij}$. Nonempty differences imply $A_i'\not\subseteq A_j'$ whenever $i<j$. Conversely take $n$ distinct upsets $B_i'$ in nonincreasing order of size and prescribe $P_{ij}=B_i'$, $Q_{ij}=B_j'$. The requests extend by upward closure and all differences are nonempty. This gives exactly the second threshold.

\emph{Negative sign.} Apply the positive construction to the dual responses $1-g(\one-a)$ with the reverse parameter order. Paths can use its common maximum and the number of upsets is unchanged by complementation. Complement bits and requests and reverse the row orders, returning to the original parameter order. On the common block and the private predecessor blocks interchange $u,1$, keeping the hidden addresses and $p,d_0$ fixed. This reverses every relevant comparison, including the projections, and preserves convexity within these binary subcubes. Formula~\eqref{eq:activate} now realizes the original labels.
\end{proof}

\section{Counting branches and selecting types}\label{sec:count}
Assume henceforth that both obstructions are absent. We first count exceptional vertices, including in trees whose clauses have been shortened.

\subsection{The component order}
Choose a topological order
\[
           A_1,\ldots,A_l,Z_1,\ldots,Z_h,\bar A_l,\ldots,\bar A_1
\]
by repeatedly taking a non-self-opposite source and its opposite sink. A self-opposite source is isolated, so this procedure leaves only self-opposite components $Z_i$. Call the three parts early, central and late. An input occurs at most once in the early part. Every nonsingleton component contains both signs since arcs change sign. Let $d$ count inputs in nonsingleton components, each once. Put
\[
          \lambda=6^{1/4}<\ph,\qquad B=\ph^{b-d}\lambda^d.
\]

Suppress recurrent binary vertices of an admissible tree. There are leaves, hence exceptions. Each resulting segment joins opposite components, since an internal transfer preserves the component of the literal travelling towards either end. At an exception at most one position can be early or central. Two would give a backwards arc, an arc between distinct central components, or a recurrent pair. For $e$ exceptions and $c$ central segments the count of early or central incidences is $e-1+c\le e$. Thus there is either one root with all positions late, or a single central segment with both endpoints as roots. In the latter case orient the central segment from one root to the other when a single rooted tree is needed. Elsewhere the position facing the parent, called the head, is early at each exception and the head components decrease strictly down the contracted tree. A transfer on a segment has its head in the component of the downstream head.

Give a root rank $b+2$ and an exception with early head rank $2+t$ if $t$ early inputs strictly precede its block. Write $r_x$ for the rank. For a nonroot exception $x$ the degree is at most $r_x$ since the remaining positions have distinct opposite types in preceding blocks. For roots use the arity bound.

\begin{lemma}\label{lem:rank}
For the set $E$ of exceptions and $R\ge2$,
\begin{equation}\label{eq:tail}
      |\{x\in E:r_x\ge R\}|\le 2\sqrt2\, B\lambda^{-(R-2)}.
\end{equation}
For fixed $a\ge0$ the sum of $r_x^a$ over $r_x>R$ is $O_a(B(1+R)^a\lambda^{-R})$.
\end{lemma}
\begin{proof}
Process the early blocks in order. Bound the number of exceptions below each offered head type, including the first exception and allowing transfers within its block. Maintain two sums, one per sign, each initialized at one and accumulating the bounds for previous types. For a singleton the cost is at most the opposite sum. Indeed the initial one pays for the exception, and before transfers the child heads are distinct and of the opposite sign. Each type of a mixed block costs at most the larger previous sum, since the first exception may have either sign. Either root costs at most the larger final sum, counting its side alone.

A singleton move adds one coordinate to the other and has Euclidean norm $\ph$. For a mixed block of size $m=p+n$ with $p,n\ge1$, order the larger coordinate first and let $p$ count its sign. The squared norm is bounded by the squared Frobenius norm
\[
   \left\|\begin{pmatrix}1+p&0\\ n&1\end{pmatrix}\right\|_F^2
       =(1+p)^2+n^2+1\le m^2+2\le6^{m/2}.
\]
The last inequality follows by induction from $m=2$. Central inputs require no moves and can be charged a factor $\lambda$ each. For the rank cutoff restart the sums at one on the suffix of eligible early blocks. At least $R-2$ inputs have been omitted if any head remains. If only roots remain use $B\ge\lambda^b$ for $R\le b+2$, and the count is zero beyond that. This proves \eqref{eq:tail}. Summing the geometric tail with a polynomial factor proves the last assertion.
\end{proof}

\subsection{The local test}
Let $\CC_s$ be the maximum number of leaves of signed type $s$ in an admissible tree, with zero allowed. The maximum exists by Lemma~\ref{lem:rank}, since leaves are exceptional. For $c\in[b]$ write $e_c$ for the Boolean unit vector.

\begin{definition}\label{def:eligible}
Form a list of data $(g,F,h,T)$ with $g\in\G$, $h(a)=g(a\vee\one_F)$ nonconstant and $T\in\Neg(h)$.
\begin{itemize}
\item For fixed endpoints take $F=\varnothing$ and $|T|\ge2$.
\item For recomputation require $g(\one_T)=0$, permitting singleton $T$. In the strict version require also $h\in\G$.
\end{itemize}
For each datum and each $c\in T$ declare the following types eligible.
\begin{description}[leftmargin=2.8em]
\item[$+z$] There exist $f\in\G$ with $f\le g$ and $S\in\Pos(f)$ containing $c,z$ with $z\ne c$.
\item[$-y$] We have $y\in T\setminus\{c\}$ and $g(\one-e_c)=1$.
\end{description}
Let $\GG_q(\G)$ be the maximum of $\CC_s$ over eligible types, with zero included.
\end{definition}

Always $T\cap F=\varnothing$ and $g(e_c)=0$. We record simplifications which will be used in the necessity proof.

\begin{proposition}\label{prop:test}
For fixed endpoints and ordinary recomputation the positive test is equivalent to having $c,z\in S\in\Pos(f)$ distinct, $f\in\G$ and $f(e_c)=0$. For ordinary recomputation the negative test is equivalent to having $y,c$ distinct in $T_0\in\Neg(g)$ with $|T_0|\ge3$ and $g(\one-e_c)=1$. All three quantities $\GG_q$ are polynomial-time computable in the explicit support representation.
\end{proposition}
\begin{proof}
An essential input belongs to a minimal support of each sign, by minimizing at the two ends of a Boolean edge on which the response changes. For the positive test take a minimal one-support of $f$ containing $c$. It has at least two elements. Use $g=f$ and, for ordinary recomputation, fix all other elements of that support to one. The new support is $\{c\}$. The converse follows from $f\le g$. For the negative test fix $T_0\setminus\{y,c\}$ to one. Minimality leaves $\{y,c\}$ as a new support. Conversely a new $T$ comes from some $T_0\subseteq T\cup F$ containing all of $T$ and at least one further input.

In the strict version test pairs $g,h\in\G$. If a fixing set exists, all its positions are inessential for $h$. Fixing all inessential positions of $h$ therefore works as well. The comparison $f\le g$ says that every minimal one-support of $f$ contains one of $g$. These tests are polynomial.

For clarity we give the leaf computation. For an essential type $s$ and component $A$ evaluate in topological order
\[
 V_s(A)=\max\left(\{0,\one_{\{s\in A\}}\}\cup
 \left\{\sum_{y\in S\setminus\{x\}} V_s([\bar y]):
     x\in A\cap S,\ S\text{ is not a recurrent binary}\right\}\right),
\]
where $S$ ranges over the original signed clauses. The value is the best number of $s$-leaves in a branch offering a head in $A$. Within $A$ any needed transfer to the offered type uses a path of recurrent binaries. Every other premise component strictly precedes $A$. Any unused position can be closed by a leaf, since essentiality supplies both signs. Hence deletion of positions cannot improve the sum. Rooting at a vertex of the opposite sign to $s$ gives
\[
       \CC_s=\max_{S\text{ of opposite sign}}\ \sum_{y\in S}V_s([\bar y]).
\]
Inessential types have value zero. Branches may be closed at the top by one additional leaf, so \eqref{eq:tail} bounds the bit lengths by $O(b)$.

Finally, for different positions $x,y$ of the same signed clause,
\begin{equation}\label{eq:mono}
                \CC_x\le\CC_{\bar y}.
\end{equation}
Replace each $x$-leaf by the shortened binary on $x,y$ and a leaf of type $\bar y$. In particular capacity is constant on components and cannot decrease along a descending branch.
\end{proof}

\section{A uniform bound on the number of parameters}\label{sec:code}
We prove the estimate in a weighted form. Dependence on the distribution of ranks will be needed a second time after cutting a tree. Our decoder is always the information order. General adjacency labelling schemes for trees \cite{trees} allow other decoders.

Put $T_3(k)=D_k$, $T_2(k)=\{0,1\}^k$ and let $N_q(k)$ be the width of $T_q(k)$. A random maximal chain in $D_k$ determines coordinates in a uniform random order with independent fair bits. A point with $j$ determined coordinates is hit with probability $1/(2^j\binom{k}{j})$. Since at most one member of an antichain is hit, we have
\begin{equation}\label{eq:width}
 N_3(k)=\max_j2^j\binom{k}{j},\quad N_2(k)=2^k,\qquad
 N_q(k)\asymp q^k/(k+1)^{\delta_q/2}.
\end{equation}
The estimate follows from Stirling's formula at $j=\lfloor(2k+2)/3\rfloor$. In particular the least $k$ with $N_q(k)\ge n$ is $f_q(b)+O(1)$ when $n=\Theta(\ph^b)$.

\begin{lemma}[Weighted encoding]\label{lem:encode}
There is an absolute integer $a$ with the following property. For an occurrence tree as in Lemma~\ref{lem:tree} put $W=\sum_{x\in E}r_x^a$. One can satisfy the edge comparisons and \eqref{eq:avoid} in
\begin{equation}\label{eq:weighted}
      K\le \log_q W+\tfrac{\delta_q}{2}\log_q b+O(1+\log(d+1))
\end{equation}
coordinates before choosing the sections. For $q=2$ all negative words are total. For $q=3$ each negative word in the local forest defined below has at least $(2K_0-1)/3$ determined digits in the first $K_0$ coordinates, where $K-K_0=O(1+\log(d+1))$. Within this forest comparisons from positive to negative are exactly the edges. The construction permits auxiliary leaves used solely for testing adjacency.
\end{lemma}

\begin{proof}
\emph{The local forest.} Retain all exceptions, their neighbors and all negative neighbors of the positives so selected, taking the induced forest. No retained positive has an outside neighbor. Each suppressed segment keeps at most four intermediate vertices, possibly disconnected. Give these the upstream exception's rank, using the first root on the central segment. Root each component by the inherited orientation. If its root is positive add a dummy negative parent of the same rank.

Group each negative vertex $v$ with its positive children. The parent $\pi(v)$ of a group contains the positive parent of $v$ when there is one. Ranks of the negatives do not increase down the group forest. Each group has at most $4r_v$ positives, at most $16r_v^2$ child groups and height at most $16r_v$. Indeed degrees in the group are bounded by $2r_v$, ranks strictly decrease between consecutive exceptions except at the two roots, intact segments have at most five edges, and each end of a path adds at most four intermediate vertices and possibly a dummy. Charging intermediate vertices to the upstream exception and dummies to their children gives, for $a'\ge0$,
\begin{equation}\label{eq:rankcharge}
                 \sum_v r_v^{a'}\le 10\sum_{x\in E}r_x^{a'+1}.
\end{equation}

\emph{Weights.} Put $u_v=\lceil\log_2 r_v\rceil$, take $t_v=u_v$ at roots and otherwise set
\[
 t_v=\max\{u_v,\lceil t_{\pi(v)}/2\rceil\},\qquad
 w_v=q^{4096t_v},\qquad W_*=\sum_v w_v.
\]
Scales do not increase and $t_{\pi(v)}\le2t_v$. For $t_v>u_v$ charge $w_v$ to the parent. Relative to the weight of a parent of scale $t\ge2$, the total charge is at most $16\cdot2^{2t}q^{-4096\lfloor t/2\rfloor}<1/2$. For $t=1$ there is no charge. Hence $W_*\le2\sum_v q^{4096u_v}\le C W$ by \eqref{eq:rankcharge}, for example with $a=6500$. Write $w_v$ consecutive tokens for group $v$ in preorder. Its subtree is an interval of length $S_v$ with
\begin{equation}\label{eq:subtree}
 w_v\le S_v\le w_v(1+16r_v^2)^{16r_v+1}.
\end{equation}

\emph{Packing intervals.} Choose $K_0$ least with $N=N_q(K_0)\ge 2W_*$. Take the binary words for $q=2$ or a largest rank of $D_{K_0}$ for $q=3$, in lexicographic order. All words have the same number $J$ of determined digits. A cell of scale $i$ consists of words with the same first $K_0-i$ digits. By \eqref{eq:width} there are at most $C(i+1)^{3/2}q^{-i}N$ cells. For $q=3$ there are at most $i+1$ possible prefix ranks and $K_0+1\le(i+1)(K_0-i+1)$.

Place the tokens in increasing order with each subtree interval inside a cell of scale $i=c_0+2\lceil\log_2 S_v\rceil$ if $i<K_0$. Take $c_0=64$ and $C=96$, as justified below. Before crossing a cell boundary, if any interval forbidden to cross it is partially placed, undo placements back to the start of the outermost such interval. Then place the next token. To see validity, index intervals by $[a',b')$ starting at zero. At a boundary after $m$ tokens a violation means $a'<m<b'$. All violations are nested. Rolling back to $a'$ of the outermost one repairs the current boundary by nesting. For an earlier boundary after $m'\le m$ tokens the new count is $\min(m',a')$. A new violation there would require an interval $[c',d')$ with $c'<a'<d'\le m'\le m<b'$, contradicting nesting or disjointness. Thus the procedure preserves all earlier constraints.

A rollback charged to a scale $i$ boundary loses at most $2^{(i-c_0)/2}$ tokens. Total losses are bounded by
\[
    C N\,2^{-c_0/2}\sum_{i\ge0}(i+1)^{3/2}2^{-i/2}<N/2
\]
since $\sum_{i\ge0}(i+1)^2 2^{-i/2}<68$. Consequently all tokens fit. Stop as soon as the list is complete.

\emph{Short names in the suffixes.} Let $p_v$ be the longest common prefix of the words assigned to the subtree of $v$, and $i_v=K_0-|p_v|$. We have
\[
  4096t_v\le\log_q S_v\le i_v\le c_0+2\lceil\log_2 S_v\rceil.
\]
The prefix of an ancestor is a prefix of each descendant's. Groups of equal height have disjoint token intervals. Among them at most $q-1$ have a given exact prefix $p_v$, since each interval spans a boundary after that prefix between two successive next digits. Give them distinct serial numbers $a_v$ starting at one. Use the tuple
\[
       L_v=(\operatorname{height}(v),i_v,J-\rk(p_v),a_v),
\]
where $\rk$ counts determined digits. Comparable prefixes with equal tuples have equal length and rank, hence coincide, and the serial number identifies the group.

Number the positive children of each $v$ locally starting at one, writing $j(p)$ for the number of $p$. Initially a positive in group $v$ writes $p_v$ followed by $u$'s and a negative $w$ writes $p_w$ followed by ones. From the right distribute positions cyclically to four channels $(a_0,b_0)\in\{0,1\}^2$. A positive uses the two channels with $a_0$ its group depth parity, a negative the two with $b_0$ its own parity. In the common channel the names are
\[
\begin{array}{c|cc}
 &p\text{ in group }v &w\text{ negative}\\ \hline
 a_0=b_0 &(L_v,0)&(L_w,0)\\
 a_0\ne b_0 &(L_v,j(p))&(L_{\pi(w)},j(p')) .
\end{array}
\]
Here $p'$ is the positive parent of $w$ and a reserved all-zero tuple replaces its name if absent.

To check that neither endpoint writes into a required prefix, use \eqref{eq:subtree}, $r\le2^t$ and $1+16r^2\le r^7$ for $r\ge2$. Then
\[
 i_v\le66+2\big(8192t+7(16\cdot2^t+1)t\big)<2^{16+2t}.
\]
The last comparison holds at $t=1$ and the left bound grows by at most a factor of four per step. Each other field at scale $t$ meets the same bound. A parent name read at its child thus has fields less than $2^{16+4t}$. Encode an integer $n$ by $1^l0$ followed by the $l$-bit binary form of $n+1$, $l=1+\lfloor\log_2(n+1)\rfloor$. Concatenate five fields. This is prefix-free. Write a bit as $10$ or $01$, replacing zeros by $u$ on the positive side. At scale $t$ the four channels together need at most $8\cdot5(35+8t)\le4096t$ positions, also for the parent's name. In particular on an edge all the positive writes, including its other channel, fit in the suffix of the negative.

On an edge the shorter positive prefix agrees with the negative prefix. Common names coincide and inactive suffixes are compatible. Conversely distinct names disagree by a one against a zero before either name ends. A comparison therefore forces common names to coincide. At equal parities the prefix argument gives $v=w$. At unequal parities it applies to $p_v$ and $p_{\pi(w)}$, the latter being an initial part of $p_w$. Thus $v=\pi(w)$ and the local number identifies $p=p'$. Negative suffixes are determined throughout. This proves exact adjacency.

\emph{Width constants.} For the cell count one may use constants $1/8,12$ in \eqref{eq:width}, so their ratio gives $C=96$. The normalized ternary ranks have the binomial distribution with mean $2k/3$ and variance $2k/9$. For $k\ge16$ at least $7/9$ of the mass is within $\sqrt k$ of the mean, in at most $3\sqrt k$ ranks. From a mode $j$ with $2k-1\le3j\le2k+2$ the next $\ell=\lfloor\sqrt k/4\rfloor$ ratios at steps $h$ are at least $1-6h/k$. Their product is at least $1-3\ell(\ell+1)/k\ge1/2$. Summing these ranks and the mode gives the upper bound $8/\sqrt k$ for the normalized mode. The stated constants follow, using the mean rank size and total size for $k<16$.

\emph{Other vertices.} Erase the dummies. Outside the forest use all $u$ for positives and all ones for negatives. A rectangle of forbidden pairs $A\times B'$ costs one coordinate, using one on $A$, $u$ on the other positives, zero on $B'$ and one on the other negatives. Use two rectangles between exceptions and outside vertices in the two directions. Neither meets an edge. For remaining recurrent pairs with $v\io w$, supports are disjoint by absence of $\II$. A random subset of the $d$ inputs contains the first binary support and misses the second with probability $1/16$. By the union bound $O(1+\log(d+1))$ such cuts separate all ordered disjoint supports. For each cut forbid the corresponding rectangle. Shared-color edges survive.

Finally \eqref{eq:tail} gives $W=O(B)$, whence $K_0=O(b)$ and, by minimality and \eqref{eq:width}, $K_0\le \log_q W+\tfrac{\delta_q}{2}\log_q b+O(1)$. This proves \eqref{eq:weighted}.
\end{proof}

For recomputation append a section digit $u$ on positives and ordinary negatives and one on new negatives. This preserves all required comparisons and puts every occurrence in its required section. In a purely recurrent inconsistent subsystem use only the cuts, with one occurrence per clause. Aggregate each input on a positive copy by the maximum over its occurrences using it, with default zero, and on a negative copy by the minimum, with default one. All clauses remain satisfied. A violation of \eqref{eq:pair} would give occurrences sharing that input, whose parameters are ordered by construction. Thus the subsystem gives failure in $O(1+\log(d+1))$ coordinates.

Consequently, uniformly in the family,
\begin{equation}\label{eq:bound}
      \rho_q(\G)\le f_q(b)-d\log_q(\ph/\lambda)+O(1+\log(d+1))
                   \le f_q(b)+O(1).
\end{equation}
Together with Proposition~\ref{prop:inf} this proves the finiteness assertion.

\section{Turning eligible leaves into delays}\label{sec:lower}

\begin{lemma}\label{lem:select}
If $\GG_q(\G)\ge\eta\ph^b$ for a fixed $\eta>0$, then for all sufficiently large $b$ there is a context, with one common reference atom, having coverage at level $k$ exactly when
\[
                            n>N_q(k)
\]
for some $n=\Theta_\eta(\ph^b)$.
\end{lemma}

\begin{proof}
\emph{Selecting the leaves.} Take a tree attaining the capacity of an eligible type. For $+z$ use all selected leaves. For $-y$ we will need selected leaves at mutual distance greater than four, for the projection construction only. Discard possible root leaves and join two candidate leaves when their distance is at most four. The lowest common ancestor of each pair is exceptional, since a transfer has only one child. Descendant degrees at and below an exception $x$ are at most $2r_x$, including any second root. At most $(1+2r_x)^8$ ordered pairs lie within four steps below $x$. Lemma~\ref{lem:rank} gives $O(\ph^b)$ pairs. In a graph of $m$ vertices and $e$ edges, selecting vertices earlier than all their neighbors in a random ordering gives an independent set of size at least $\sum_v(1+\deg v)^{-1}\ge m^2/(m+2e)$. Thus we retain $n=\Theta_\eta(\ph^b)$ leaves in either case.

Keep their minimal connecting subtree, then delete the selected leaves. Their neighbors are distinct because incident colors are distinct. Each retains at least one edge and one free position of the selected color, called a stop. A $+z$ leaf gives a negative stop vertex asking for zero in $z$, and a $-y$ leaf a positive one asking for one in $y$. In the second case these vertices have no common neighbors. Realize the vertices as auxiliary rows of their signs, reducing supports to the incident edges and any stop. Compare the lower to the upper endpoint of each edge on its color.

If a stop can take its favorable value throughout, orient the edges towards its vertex. On each edge give both ends the bit helping the vertex from which it is oriented. Give the other stops their unfavorable values. This solves the tree. Conversely, if each negative stop is forced to one somewhere, evaluate each such vertex there and the other vertices at the minimum parameter. Every edge is ordered, so the count of edges gives a contradiction. If each positive stop is forced to zero somewhere then all are zero at the minimum, by monotonicity. Evaluate the entire tree there. This argument needs no distance restriction.

\emph{Principal rows.} Fix the datum of Definition~\ref{def:eligible} and a witnessing $c$. On a common block of $n+1$ coordinates put
\[
  v_i=(u,\ldots,1_i,\ldots,u\,;\,u),\qquad
  w_i=(1,\ldots,0_i,\ldots,1\,;\,1).
\]
Here the final digit is displayed separately. Use the convex set $D=\bigcup_{i\ne j}[v_i,w_j]$. Its only total block words are $w_j$. Input $c$ is common on $D$ and every other input sees the entire block. Use $g$ on the maxima and $f$ elsewhere, taking $f=g$ for the negative type. Only at maxima and only at total parameters in recomputation does $g$ change to $h$.

Write $P_i,Q_i$ for the upsets of positive parameters at $v_i,w_i$. Again $P_i\subseteq Q_j$ for $i\ne j$. Call $t$ available when
\begin{equation}\label{eq:available}
                     P_t\cap T_q(k)\subseteq Q_t .
\end{equation}
We show that availability suffices for arbitrary targets and that its failure at every index gives an impossible target with prescribed auxiliary signs.

\emph{Positive type $+z$.} Use $S\in\Pos(f)$ from the definition. Force zeros at minima on $S\setminus\{c,z\}$ and ones at maxima on $T\setminus\{c\}$. In $z$ place $v_i$ below its negative stop vertex. For available $t$ put $c=\one_{P_t}$ on all principal rows. Copy the sign on the remaining inputs, subject to the forced bits and the further change $z(v_t)=0$ throughout. This only decreases at minima and increases at maxima. It frees stop $t$.

Indeed $f(e_c)=0$ and $f(\one-e_c)=1$, the latter by minimality of $S$. This checks the interior and negative minima. At a positive minimum all exterior bits are one and $c$ or $z$ is one, which suffices by minimality. Positive maxima use $g(\one-e_c)=1$. At a negative maximum on $T_q(k)$ the inclusions force $c=0$, so $h(\one_{T\setminus\{c\}})=0$ suffices. At partial parameters in recomputation use $g(\one_T)=0$.

If every index is unavailable, choose $s_i\in(P_i\setminus Q_i)\cap T_q(k)$. At $s_i$ the negative maximum forces $c=0$, so its paired positive minimum forces $z=1$. The corresponding stop is blocked.

\emph{Negative type $-y$.} Input $c$ is essential for $h$, hence for $g$. Take $S\in\Pos(g)$ containing $c$. It has size at least two by $g(\one-e_c)=1$. Force zero at minima on $S\setminus\{c\}$ and one at maxima on $T\setminus\{c,y\}$. In $y$ put the positive stop vertex below $w_i$. For available $t$ use $c=\one_{\bigcup_iP_i}$, copy the sign elsewhere subject to the forced bits, and put $y(w_t)=1$ throughout. This frees stop $t$.

Positive minima use $c=1$ and minimality of $S$. Negative minima and interiors use $g(e_c)=0$, $g(\one-e_c)=1$. Positive maxima are immediate. At a negative $w_i$ on $T_q(k)$, if $i\ne t$ use $y=0$ and if $i=t$ use $c=0$ by \eqref{eq:available} and the crossed inclusions. Minimality of $T$ for $h$ suffices. At negative partial parameters in recomputation all ones lie in $T$, so $g(\one_T)=0$ applies. If all indices are unavailable, at each $s_i$ the minimum forces $c=1$ and the negative maximum forces $y=0$, blocking the positive stop.

\emph{Realization of the contacts.} We verify the simultaneous projections, including overlaps between $S$ and $T$. In each input the auxiliaries directly touching a principal have no other required comparison on that input. A private Boolean marker groups these rows with the principals and separates the remaining auxiliaries, on which the inclusive predecessor code of Proposition~\ref{prop:inf} applies. Use a constant all-one private code on the principals. The special input $c$ has no contacts and omits the common block.

For a contact from $v_i$ to an upper auxiliary give that row the first $n$ digits of $v_i$ followed by zero and the principal private code on that input. Only $v_i$ precedes it and no principal follows it. For a lower auxiliary below $w_i$ use the block of $w_i$ and put $u$ in place of one private principal digit. It precedes just $w_i$ and no principal precedes it. These two forms of contact are incomparable in the common block. For each endpoint and input there is at most one contact of its prescribed direction.

All other lower rows have common block entirely $u$. An upper row without a contact copies $w_i$ if a lower row with that block precedes it on any input seeing the block, and otherwise uses all $u$. This prescription is unambiguous. Lower rows pinning maxima only have their own partners on the other inputs. Positive stops with contacts have no common tree neighbor, and forcing pairs for omitted tree positions are private. Upper rows with a final zero have only all-$u$ auxiliary predecessors apart from the principal contact. Thus every required comparison survives.

All inputs see $p$. Exactly the inputs outside $F$ see $d_0$. For each $j\in F$ add a private digit one on principal rows, $u$ on auxiliaries except for upper rows with a direct contact in $j$, where it is one. Those upper rows still have a partial common block, since $n\ge2$. No lower contact uses an input of $F$, since $T\cap F=\varnothing$. Consequently all auxiliary projections are partial and the intended fixings occur exactly at principal maxima in recomputation. Use hidden addresses and \eqref{eq:activate}, then relax the auxiliary signs as in Section~\ref{sec:aux} for the coverage direction.

Finally the $s_i$ must be incomparable by the crossed inclusions. Conversely any $n$-element antichain in $T_q(k)$ gives the required differences by closing the $(v_i,s_i)$ upwards on the principals. This proves the claimed threshold. For example, with ten stops the first failure is at level three for the fixed construction and four for the recomputed construction.
\end{proof}

\subsection{An alternating family}\label{sec:alternating}
We give explicit trees that will also distinguish the three conventions. For $m=b-3\ge2$ use colors $r_1,\ldots,r_m,z$ and two spare inputs $x,c$. Vertices are the empty word and increasing sequences from $[m]$ starting with an odd number and alternating in parity. Appending $j$ gives an edge of color $r_j$. Regard the empty word as ending in zero. Vertices ending with the parity of $m$ are negative, the others positive. Attach an extra positive leaf in $z$ to every negative vertex.

At each original positive vertex take the disjunction of its incident inputs, at each negative one the conjunction, including $z$. Add the projection $z$ for the extra leaves. Call this family $\mathcal A_m$. Let $e_j'$ denote $r_j$ signed as the vertex ending in $j$. An early order is
\begin{equation}\label{eq:order}
             +x,-c,+z,e_m',\ldots,e_1',
\end{equation}
followed by its opposites in reverse. Each nonroot vertex offers its early type to the parent and all other positions are late with opposites earlier than the head. All root positions are late. Thus all arcs go forward and the early order alternates.

Writing $F_1=F_2=1$ for the Fibonacci sequence, the number of words ending in $j$ is $F_j$, by summing previous opposite-parity endings with the empty prefix allowed for odd $j$. Summing endings of the parity of $m$, including the root for even $m$, gives $F_{m+1}$ negative vertices. Therefore
\[
                   \CC_{+z}(\mathcal A_m)\ge F_{b-2}.
\]
Adjoin $x\wedge(c\vee z)$ and $c\vee z$. The new positive pair is $\{c,z\}$ and the new negative pairs are $\{x,c\},\{x,z\}$. All arcs still go forward. Type $+z$ is eligible in all conventions, using the first response as $f=g$ and fixing $x$ to one for recomputation. For fixed endpoints take the one-support $\{x,c\}$. Lemma~\ref{lem:select}, \eqref{eq:width} and \eqref{eq:bound} now prove the formula for $M_b(q)$ and the right-to-left implication of \eqref{eq:class}.

\section{Cutting a proof with few eligible leaves}\label{sec:cut}
We prove the converse in \eqref{eq:class}. Suppose along a near-maximizing subsequence that $\GG_q(\G)/N\to0$, where $N=\ph^b$. By \eqref{eq:bound}, $d\le d_*$ for a constant $d_*$. Choose a context whose first failure is $\rho_q(\G)$, possible by discreteness for large $b$. A purely recurrent contradiction would cost only $O_{d_*}(1)$ parameters. Thus we can take a tree from Lemma~\ref{lem:tree}. By \eqref{eq:weighted}, $W=\Omega(N)$, and the moment tail in Lemma~\ref{lem:rank} implies $|E|=\Omega(N)$ by discarding a sufficiently high fixed tail.

Fix an integer $R>d_*+5$. We will choose it large \emph{before} taking $b$ sufficiently large. Constants with a subscript $d_*$ below are independent of $R$. Call a type frequent if its capacity is at least $\lambda^{-R}N$. For sufficiently large $b$ no frequent type is eligible.

\begin{lemma}\label{lem:cut}
There is a rooted initial subtree $H$ whose complementary forest $L$ has the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Each component of $L$ starts at a nonunit positive vertex joined to a negative vertex of $H$, its \emph{anchor}. Anchors are nonunit. All heads in $L$ and at anchors are frequent.
\item In $L$ at most $R+2d_*+2$ colors occur, including the attaching colors. Degrees are at most $R+2$ and there are at most $R+2$ exceptions along a descending path.
\item The vertices in $H$ can be encoded internally as in Lemma~\ref{lem:encode}, before choosing sections, in $K$ coordinates with
\begin{equation}\label{eq:short}
 \tfrac12 b\log_q\ph\le K
 \le f_q(b)-R\log_q\lambda+O_{d_*}(\log(R+2)).
\end{equation}
For $q=2$ the anchor words are distinct and total. For $q=3$ each has at least $K/3$ determined digits.
\end{enumerate}
\end{lemma}

\begin{proof}
In the contracted tree retain the roots and all exceptions of rank greater than $R$ or of nonfrequent head type. Denote this set by $B_0$. It is closed towards the roots by rank descent and \eqref{eq:mono}. Occurrences of a given early head type at exceptions are incomparable by descent. Cutting below all of them at once produces that many leaves of the given type. The early blocks of rank at most $R$ involve at most $R+d_*$ inputs, allowing for the last mixed block. Thus for each fixed $a'\ge0$,
\begin{equation}\label{eq:b0}
 \sum_{x\in B_0}(1+r_x)^{a'}
 \le C_{a',d_*}\,N(1+R)^{a'+1}\lambda^{-R}.
\end{equation}
Indeed use Lemma~\ref{lem:rank} on the high ranks and the frequency threshold for each of the remaining head types.

Restore all segments inside $B_0$. On every exit include the full segment and its next exception. If that exception is positive include its immediate negative children in the uncontracted tree as well. At each resulting negative frontier vertex keep its positive unit children in $H$. Leave in $L$ only branches starting at nonunit positives. The frontier vertices having such branches are the anchors. They have a parent and a child. From the first exception beyond $B_0$ all head capacities are frequent by \eqref{eq:mono}. All subsequent early head blocks have rank at most $R$, and transfers stay in their block. Distinct indices on the exceptional positions, strict descent and the bound on mixed blocks prove (i) and (ii).

For (iii) keep temporarily one child in $L$ at each anchor, as a leaf, deleting the rest of $L$. This truncation is an admissible tree. A retained binary transfer is either intact or reduced to a leaf. Shortening a longer clause cannot produce a recurrent pair. The roots stay the same and a new terminal head on a transfer has the block of the downstream head. The rank estimates therefore apply to the truncated tree itself.

For each exit at $x\in B_0$ there is at most one first outside exception, followed by at most two further generations of retained vertices. There are at most $r_x$ exits. Accordingly $O((1+r_x)^3)$ additional exceptions of rank at most $r_x$ are charged to $x$, independently of transfer lengths. Recompute the weights of Lemma~\ref{lem:encode} on this tree. Its rank moment is bounded by
\[
  W'\le C\sum_{x\in B_0}(1+r_x)^{a+3}
       \le C_{d_*} N (1+R)^{a+4}\lambda^{-R}.
\]
Taking logarithms yields the upper bound in \eqref{eq:short}. Padding by $u$ on positives and one on negatives achieves the lower bound if necessary, for $b$ large with $R$ fixed.

Each temporary leaf is exceptional, so both it and its anchor are in the local forest. Exact adjacency distinguishes every two anchors by the leaf of either one. In base three the initial rank is at least $(2K_0-1)/3$ and padding adds determined digits on negatives. Only $O_{d_*}(1)$ other digits were appended. This proves the claimed rank bound for large $b$. Erase the temporary leaves. Their role was solely to enforce adjacency, so there is no need for the shortened unit to be an actual clause at its row.
\end{proof}

We must now encode $L$ at an additional cost $O_{d_*}(\log(R+2))$, with no term growing in $b$. Use three forbidden rectangles to exclude $H^+\times L^-$ and $L^+\times H^-$ except for the product of the roots of $L$ with the anchors. The latter exclusion uses one rectangle for nonroots and one for nonanchors. What remains is to handle that product and the internal comparisons of $L$.

\subsection{Moving unit occurrences}
In the next lemma $g$ always means the base response. It is important to use the base even on a parent whose occurrence will be evaluated at a total parameter.

\begin{lemma}\label{lem:move}
Consider $m\ge1$ edges of the same color $c$ from positives $v_i$ to negative leaves $w_i$. Suppose $g_{v_i}(e_c)=1$. By replacing the leaf rows within $U$, preserving the required unit and the edge comparisons, one can assign $O(1+\log m)$ labels to the parents so that $v_j\io w_i'$ implies different labels at $j$ and $i$.
Dually, for negative parents $w_i$ and positive leaves $v_i$ the conclusion holds with $g_{w_i}(\one-e_c)=0$ and comparison $v_i'\io w_j$.
\end{lemma}
\begin{proof}
Split rows into visible coordinates $Y=Y_c$ and the remaining coordinates $E'$. We have $(v_i)_Y\io(w_i)_Y$ but $(v_i)_{E'}\nio(w_i)_{E'}$. If no $v_j\io w_i$, leave the leaf unchanged and use an empty label. Otherwise choose a minimal external part $a_i$ among the $v_j\io w_i$ and put $w_i'=((w_i)_Y,a_i)$. This lies between such a $v_j$ and $w_i$, hence is active by convexity. Its base response takes value one at $e_c$ by monotonicity, so the negative unit is necessary. Its projection is unchanged and $v_i\nio w_i'$.

If $v_j\io w_i'$, minimality gives $(v_j)_{E'}=a_i$. Give distinct external parent parts distinct binary names of length $\lceil\log_2 m\rceil$. Label $i$ by a position distinguishing $(v_i)_{E'}$ from $a_i$ and the bit of the former there. The label of $j$ must differ. Empty labels cause no exception.

For the dual case take a maximal external part $a_i$ of a parent $w_j$ above $v_i$, when one exists. Put $v_i'=((v_i)_Y,a_i)$. It is above $v_i$ and below such a $w_j$. Hence its base response vanishes at $\one-e_c$ and the positive unit is necessary. Now $v_i'\io w_j$ forces $(w_j)_{E'}=a_i$. Use the same binary labels starting from the parent names.
\end{proof}

The last step is the familiar separation of consecutive arcs by a differing bit, related to arc graph coloring \cite{arc}. Convexity is used to make the external parts coincide exactly. Only a leaf occurrence moves, and the one bit used by its edge remains necessary. Other occurrences of the same row need not move.

\section{Reusing coordinates with fixed endpoints}\label{sec:fixed}
Consider $q=3$. At any nonunit positive of $L$ with head $+z$ and child color $c$, the response $f$ satisfies $f(e_c)=1$. Otherwise Proposition~\ref{prop:test} makes its frequent head eligible. At every nonunit negative of $L$ or anchor, with head $-y$ and child color $j$, the response $g$ satisfies $g(\one-e_j)=0$ by the negative test.

No such positive can precede such a negative globally. Indeed $f\le g$ would require $j=c$ by evaluation at $e_c$. But minimality of the positive support containing $z,c$ gives $f(\one-e_c)=1$, another contradiction. This also settles all potentially required comparisons between roots of $L$ and anchors, provided the actual edges are preserved.

Apply Lemma~\ref{lem:move} separately for every color to negative unit leaves of $L$, and its dual to positive unit leaves. At each nonunit parent record the list of colors of its unit children and their labels. The number of colors is bounded in terms of $R,d_*$. All units are exceptional and thus number $O(N)$. Consequently the number of lists is at most $b^{C_R}$, allowing the exponent to depend on $d_*$. Give each leaf the list of its parent. A nonunit positive with the same list as a negative leaf cannot globally precede it, since it also has a unit child of that color with the same label. The dual statement holds for a positive leaf and a nonunit negative. Opposite units are never adjacent in $L$ because each component starts with a nonunit positive.

\begin{lemma}\label{lem:fixed}
In the fixed convention the encoding of $H$ extends to the modified tree in $K+O(1)$ coordinates.
\end{lemma}
\begin{proof}
Reserve the last $\lfloor K/10\rfloor$ of the $K$ coordinates as a second block. By Lemma~\ref{lem:cut} each anchor has some determined digit $\sigma$ at least $K/10$ times in the first block. Its entire descendant forest in $L$ uses this digit. Exclude comparisons across different digit classes within $L$ by two rectangles, and between opposite units by one more.

Color the $l$-subsets of the first block by the $J\le b^{C_R}$ possible lists of positive parents, using a dummy color if needed. For fixed $l>C_R+2$ one can ensure that every subset of size at least $K/10$ contains an $l$-subset of every color. Indeed independent uniform colors give failure probability at most
\[
             2^K J\exp\left(-\binom{\lfloor K/10\rfloor}{l}/J\right)<1
\]
for large $b$, since $K=\Theta(b)$.

Each nonunit positive writes $\sigma$ on such a subset of its anchor's $\sigma$ positions carrying its list, and $u$ elsewhere in the first block. Each of its unit children writes $\sigma$ on that subset and $1-\sigma$ elsewhere. A comparison in this class forces equality of subsets, hence of lists. Nonunit negatives write $\sigma$ throughout this block, and unit positives write $u$ throughout.

In the second block use a different equal-size subset for each negative parent's list, possible since the middle binomial coefficient grows exponentially. The parent writes one on the subset and zero elsewhere. Its positive leaves write one on the subset and $u$ elsewhere. The other positives write $u$ throughout this block and other negatives write one throughout. Again a comparison of the relevant kind forces list equality.

All internal edges survive. Every root of $L$ is below its anchor on the parameters because it uses only the chosen anchor positions in the first block and $u$ in the second. The earlier global exclusions and the list argument now give \eqref{eq:avoid}. The number of additional rectangles is absolute.
\end{proof}

\section{Reusing coordinates under recomputation}\label{sec:binary}
An ordinary negative may stay partial, whereas a new negative must be total. We first make a short list of positive names against which a new negative must be tested. Then we place the ordinary comparisons and the tests of names on the very same anchor words. This construction works for either recomputation convention.

\subsection{Grouping the anchors}
Take $m=R^6$ and group anchors by their first $K-2m$ coordinates, possible for large $b$ after fixing $R$. All descendants in $L$ copy that binary prefix. Since the anchor words are distinct, there are at most $2^{2m}$ anchors per group. Under a single anchor the number of exceptional vertices of $L$ is at most $(R+3)^{R+4}$, by contracting transfers and using Lemma~\ref{lem:cut}. This estimate places no restriction on the lengths of recurrent paths. In particular we count names of nonunit positives by their supports below, never by the number of such occurrences.

At a new negative in $L$ of head $-y$ and child color $c$ one has $g(\one-e_c)=0$ for its base response $g$. Otherwise the head would be eligible, since its actual total response supplies the new support and in the strict case belongs to $\G$. In each group apply the dual part of Lemma~\ref{lem:move} by color to the unit positive children of new negatives.

Give a nonunit positive the name consisting of its positive support and head color. Give a unit positive child of a new negative the name consisting of its color and the label from the lemma. Use a reserved name for other positive leaves, with the three categories disjoint. For each new negative $w$ in $L$, write $J_w$ for the names of its neighbors in $L$. Then
\begin{equation}\label{eq:names}
 |J_w|\le R+2,\qquad \log(P+2)=O_{d_*}(R+\log m),
\end{equation}
where $P$ counts distinct positive names in one group. Indeed the support is on $O(R+d_*)$ colors. For unit children the label count is logarithmic in the number of units in the group, hence $O(m+R\log R)$.

\begin{lemma}\label{lem:match}
Within a group, if a positive's name occurs in $J_w$, its row cannot globally precede $w$.
\end{lemma}
\begin{proof}
A unit neighbor is covered by the dual leaf lemma, since its color and label identify the relevant class of parents. The reserved name is absent from $J_w$ because a leaf has just one neighbor. For the name of a nonunit positive child of color $c$, any positive response with that support is one at $\one-e_c$ by minimality, whereas $g$ is zero there. For the name of the positive parent of $w$, let $c$ be the edge color and $+z$ the parent's head. A globally preceding positive with that name would supply $f\le g$ with $c,z$ in its support. Together with the new support of $w$ containing $c$ this makes $+z$ eligible. This contradicts frequency. Every new negative in $L$ has a positive parent in $L$.
\end{proof}

\subsection{A simultaneous choice of coordinates}
Split the last $2m$ positions into blocks $I,B$ of size $m$. For a binary anchor tail $x$ and a binary word $\sigma$ write $Z(x,\sigma)=\{i:x_i=\sigma_i\}$. The first block will carry an ordinary comparison code. The second uses a cover-free family, in the sense of the classical disjunct-matrix literature \cite{macula,cover}.

\begin{lemma}\label{lem:mask}
For sufficiently large $R$ and $P$ as in \eqref{eq:names} there are sets $F_a\subseteq B$ indexed by the names, and a list of at most $2(R^5+1)$ masks $\sigma$, such that for every $x$ some listed mask gives $Z=Z(x,\sigma)$ with
\begin{equation}\label{eq:mask}
 |Z\cap I|\ge m/2,\qquad
 Z\cap\left(F_a\setminus\bigcup_{j\in J}F_j\right)\ne\varnothing
       \quad(a\notin J,\ |J|\le R+2).
\end{equation}
\end{lemma}
\begin{proof}
Partition $B$ into $t=R^5$ blocks of length $R$. For each name include each whole block independently with probability $1/(s+1)$, $s=R+2$. For a fixed $a,J$ as above a block is private to $a$ against $J$ with probability at least $1/(4(s+1))$. The probability of any missing private block is at most
\[
                    (P+2)^{s+2}\exp(-t/(4(s+1)))<1
\]
by \eqref{eq:names}. Fix such a family.

On $I$ use one of the two constant masks, choosing a majority digit of $x$. On $B$ repeat the same $R$-bit word on every block. Fix any $t+1$ distinct candidate words, possible since $2^R>t$. Each block of $x$ forbids just one word, its complement. At least one candidate therefore agrees somewhere in every block simultaneously. In particular it agrees in a private block for every required pair $a,J$.
\end{proof}

\subsection{Coding the ordinary comparisons}
For the forest in $L$ under one anchor, first ignore totality and encode all its vertices using only $u,1$. Use the local forest of Lemma~\ref{lem:encode}, without the anchor. Its size $n$ is at most $(R+3)^{O(R)}$ and its maximum degree at most $D=R+2$. Indeed each contracted segment retains at most four intermediate vertices, and the initial path at each root contributes at most two before the first exception.

For the local forest independently write one with probability $1/(D+1)$ on each positive, otherwise $u$. A negative writes one if some neighbor does, $u$ otherwise. Each edge is ordered. Any nonedge is excluded with probability at least $1/(4(D+1))$. Thus $O(D\log(n+2))$ coordinates suffice by summing the failure probabilities over at most $n^2$ pairs. This is the bounded-degree bipartite complement estimate recalled in \cite{jukna}.

Use $u$ on outside positives and one on outside negatives. As in Lemma~\ref{lem:encode}, two rectangles separate exceptions from outside vertices, and cuts on the $d$ inputs separate globally comparable recurrent pairs, which have disjoint supports. For these rectangles use $u$ instead of zero on the negative side. Even all $2^{d_*}$ cuts cost only a constant depending on $d_*$. This local code preserves all edges and excludes every globally ordered pair in the forest, including after the leaf changes, since the changed leaves are exceptions. It takes $O_{d_*}(R^2\log R)$ coordinates.

\subsection{Combining the two requirements}
Choose a mask for each anchor as in Lemma~\ref{lem:mask}, using the same ordered list within a group. Append the mask index and $|Z|$ in binary to the anchor and to all its descendants in $L$. On the remaining vertices of $H$ append $u$'s for positives and ones for negatives. These $O(\log R)$ coordinates preserve all edges of $H$. A positive-to-negative comparison within $L$ or from a root of $L$ to an anchor requires the same prefix, mask and size of $Z$. Indeed each of the recorded fields is total on both sides of such a comparison.

Under an anchor use the same positions of $I\cap Z$ for the local code, which fits by \eqref{eq:mask} for large $R$. Replace each one there by $\sigma_i$, keeping $u$ unchanged. Pad unused positions there with $u$ for positives and $\sigma_i$ for ordinary negatives. Write tails as follows.
\begin{itemize}
\item A positive of name $a$ writes $x$ outside $Z$, the local code in $I\cap Z$, and $\sigma_i$ on $F_a\cap Z$. Its remaining digits are $u$.
\item An ordinary negative writes $x$ outside $Z$, the local code in $I\cap Z$, and $\sigma_i$ throughout $B\cap Z$.
\item A new negative $w$ writes $\sigma_i$ on $Z\cap(I\cup\bigcup_{j\in J_w}F_j)$ and $1-\sigma_i$ everywhere else in the tail.
\end{itemize}

Every root is below its anchor. Ordinary edges are preserved by the local code. A neighbor of a new negative has the same anchor, writes $1-\sigma_i$ outside $Z$, and can specify a digit inside $Z$ only where the negative writes $\sigma_i$. Thus these edges are preserved as well.

Suppose a positive compares to an ordinary negative or to an anchor. Every position outside the positive's $Z$ is $1-\sigma_i$, impossible inside the other $Z$, where only $\sigma_i$ or $u$ can occur. Thus the other $Z$ is contained in the first. Equal sizes force equality and hence identical anchor tails. By distinctness of the anchor words this is the same anchor. For an ordinary negative the local code now applies. For an anchor the only remaining comparisons are actual attaching edges.

For comparison to a new negative $w$ in $L$, the two anchors may differ. If $a\notin J_w$, apply \eqref{eq:mask} using the \emph{positive's} $Z$. At the private coordinate the positive writes $\sigma_i$ and the negative writes $1-\sigma_i$ regardless of its own $Z$. This excludes the comparison. Otherwise Lemma~\ref{lem:match} excludes global precedence. The external rectangles from Section~\ref{sec:cut} and the final section digit finish the construction. All digits on new negatives are determined.

\begin{proof}[Conclusion of Theorem~\ref{th:main}]
In all conventions the tree contradiction has now been encoded in at most
\[
             f_q(b)-R\log_q\lambda+O_{d_*}(\log(R+2))
\]
coordinates. The constant in this last bound is independent of $R$. In the fixed case the subset size can depend on $R$, but it uses existing coordinates. In recomputation only the two indices of size polynomial in $R$ cost additional bits. Since the first failure is at least $f_q(b)-C$ for some fixed $C$, choose $R$ large enough and only then take $b$ sufficiently large on the subsequence. The resulting earlier failure is a contradiction. This proves necessity and completes the theorem.
\end{proof}

\section{Separations, maximal families and exact computation}\label{sec:examples}

\subsection{What a large tree alone implies}
The distinction between the two signs does not prevent extracting many positive leaves if their eligibility is ignored.

\begin{corollary}\label{cor:positive}
For a near-maximizing sequence in any convention one has
$\max_i\CC_{+i}=\Omega(\ph^b)$. This necessary condition is insufficient even when the early order is fully alternating.
\end{corollary}
\begin{proof}
As at the start of Section~\ref{sec:cut}, $d=O(1)$ and some proof tree has $\Omega(\ph^b)$ exceptions. Ignore the central segment. Call a descending segment useful if some edge on it descends to a positive vertex. A nonuseful segment is a single edge from a positive exception to a negative one. Let $m$ count useful segments ending at exceptions of rank at most $R$. Every low-rank positive exception other than a root arrives by a useful segment. Charging the nonuseful segments to their parents gives
\[
 |E|\le 2+m+R(m+2)+\sum_{x\in E,\ r_x>R}(1+r_x).
\]
Choose a large fixed $R$ by Lemma~\ref{lem:rank}. Then $m=\Omega(\ph^b)$. Take one edge descending to a positive on each counted segment. Its downstream type lies in the early component of the terminal head. Only $R+d$ colors are possible. The segments selected for one common type are incomparable by descent. Cutting below the selected positives simultaneously yields the asserted bound. The pure family below proves insufficiency.
\end{proof}

\subsection{Two strict inclusions}
Proposition~\ref{prop:test} shows that the ordinary positive types coincide with the fixed ones. Every ordinary negative type has an original witness of size at least three, also valid for fixed endpoints. The strict list is contained in the ordinary one. Theorem~\ref{th:main} gives the two inclusions in Theorem~\ref{th:sep}.

Consider first the pure family $\mathcal A_m$ from Section~\ref{sec:alternating}. In a disjunction any one position of its positive support suffices for truth. In a conjunction every position of its negative support is necessary. Neither test for fixed endpoints can succeed. Hence $\GG_3=0$ despite $F_{b-2}$ leaves of type $+z$ and a fully alternating order. All three deficits tend to infinity. Otherwise a bounded-deficit subsequence would contradict \eqref{eq:class}.

\paragraph{Ordinary but not strict recomputation.}
Adjoin to $\mathcal A_m$ just $g=x\wedge(c\vee z)$. The order \eqref{eq:order} remains valid. The positive support $\{c,z\}$ and $g(e_c)=0$ make $+z$ eligible in ordinary recomputation. The only proper nonconstant restrictions of $g$ by fixing ones are $c\vee z$ and $x$, both absent. A pure disjunction has no such restriction, and any remaining input of a restricted conjunction is compulsory in the original conjunction. This rules out the negative test. It also rules out the positive test with a conjunction as upper response, since $f\le g'$ with $c$ compulsory for $g'$ makes $c$ compulsory for $f$, inconsistent with $c$ belonging to a nonsingleton minimal zero-support of $f$. Thus $\GG_{2,s}=0$.

\paragraph{Fixed endpoints but not ordinary recomputation.}
Dualize $\mathcal A_m$ by interchanging conjunction and disjunction. Rename $z$ as $y$, and use the spare inputs $d',c$ to add $g=d'\vee(c\wedge y)$. An early order is
\[
           -d',+c,-y,\bar e_m',\ldots,\bar e_1'.
\]
Here $\bar e_j'$ denotes the opposite of $e_j'$. All arcs go forward. We have $\CC_{-y}\ge F_{b-2}$, and $\{c,y\}$ witnesses eligibility of $-y$ with fixed endpoints since $g(\one-e_c)=1$. No one-support of size at least three satisfies the ordinary negative test. The only ordinary positive type is $+d'$, from the supports $\{d',c\},\{d',y\}$. But every negative support containing $d'$ is a singleton. A positive leaf of that color therefore has a neighbor of degree one, so $\CC_{+d'}=1$. This proves both strict separations already in acyclic graphs.

\subsection{A quantitative result for maximal families}
In any symmetric component order let $\ell$ be the maximum length of an alternating subsequence of early singleton signs beginning with a positive, allowing the empty subsequence. A finite-index family is maximal if it has no proper finite-index extension at the same arity. Put $H_q=M_b(q)-\rho_q(\G)$.

\begin{theorem}\label{th:max}
For every maximal family and every symmetric component order,
\[
               1+H_{2,s}\asymp 1+H_2\asymp 1+H_3\asymp 1+b-\ell
\]
with absolute constants. For arbitrary finite-index families $1+b-\ell=O(1+H_q)$ still holds.
\end{theorem}
\begin{proof}
Before removing mixed blocks let $t$ be the largest number of disjoint adjacent same-sign pairs of early singletons. Set $D=d+2t$. Two successive singleton additions of the same sign have norm $1+\sqrt2<\lambda^2$. Thus Lemma~\ref{lem:rank} works with $\ph^{b-D}\lambda^D$ in place of $B$ up to an absolute factor, since the rank cutoff splits at most one chosen pair. Repeating the moment bound and \eqref{eq:bound} gives
\[
            H_q\ge D\log_q(\ph/\lambda)-O(1+\log(d+1)).
\]
The purely recurrent case satisfies the same estimate by its logarithmic cost. As $d\le D$, this gives $D=O(1+H_q)$. A run of $s$ identical signs loses $s-1\le 2\lfloor s/2\rfloor$ positions. Deleting mixed early blocks adds at most $d/2$ new joins of runs, and discarding an initial negative costs at most one further position. Therefore $b-\ell\le1+3d/2+2t$.

For $\ell\ge5$ place the augmented family of Section~\ref{sec:alternating} in the chosen subsequence, ignoring the other inputs. Every added arc goes strictly forward between distinct components, so no component changes and no added response has a recurrent pair. Neither obstruction is created. By maximality all these responses are present. The selector on the $\ell$ inputs gives $\rho_q\ge f_q(\ell)-O(1)$ in all three conventions. Since $\log(b/\ell)=O(b-\ell)$ this proves the other bound. For $\ell<5$ use $H_q=O(b)$. This also proves the last assertion of Theorem~\ref{th:sep}.
\end{proof}

\subsection{An exact finite test in the acyclic case}
\begin{theorem}\label{th:finite}
If the signed graph is acyclic, the exact index in each convention can be computed by examining contexts with one reference atom and at most
\[
                 2^b T_b^2+2\quad\text{original atoms},
             \qquad T_b=\lceil2\sqrt2\,\ph^b\rceil .
\]
\end{theorem}
\begin{proof}
If the index is positive choose a context attaining it. All occurrences in a contradictory tree are exceptional. Mark their underlying rows in $U$, at most $T_b$ by \eqref{eq:tail}. Group original atoms by the set of inputs seeing them, including the empty set. In each of the at most $2^b$ blocks keep one coordinate witnessing each failed directed comparison between marked rows on that block. If the rows have conflicting determined digits, use such a conflict as witness. For each marked row partial on the block keep one occurrence of $u$. This uses at most $T_b(T_b-1)+T_b$ coordinates per block.

Construct a section of the block projection. For a reduced tuple $y$ keep its retained digits. On an omitted coordinate take any determined value proposed there by a marked row whose retained projection is below $y$. Opposite proposals are impossible because a conflicting coordinate would have been kept. If there is no proposal use $u$ for partial $y$ and zero for total $y$. Proposals persist under refinement and the arbitrary zero is introduced only at a maximum. The section is monotone. It reconstructs every marked block exactly, since a proposing row at a marked projection was originally below it by the directed witnesses, and a partial marked row still has a retained $u$. Totality is preserved and reflected on each block.

The product section $\iota$ therefore preserves and reflects the global order, each projected preorder and totality on each vocabulary. Take $\iota^{-1}(U)$, which is convex, and pull back the responses. Add $p=0$, $d_0=u$ as in \eqref{eq:activate}. All inputs see $p$. All see $d_0$ for fixed endpoints and none sees $d_0$ for recomputation, giving precisely the required local rigidity. The active points on each section correspond to their images.

Every target on the reduced product extends to the original by upward closure of its positive images, since the order is reflected. An original solution restricts along $\iota$ by preservation of all local comparisons. Earlier coverage therefore persists, while the marked rows retain the contradiction in \eqref{eq:pair}. The new first failure equals the original index by maximality of that value.

Enumerate finite visibility blocks, convex sets and monotone labels as above, filtering total responses in the strict case. Formula~\eqref{eq:activate} realizes each such profile. Discard those passing Lemma~\ref{lem:test} and check the remaining ones through level $|U|+1$ for their own base sets. Take the maximum with zero. This also handles index zero.
\end{proof}

The vocabulary bound gives decidability. The enumeration may be very large. An extension of this exact computation to general finite-index families would have to control the information carried by arbitrarily long recurrent segments. The estimates for near maximizers avoid bounding their lengths.


\begin{thebibliography}{99}\small
\bibitem{trees} S. Alstrup, S. Dahlgaard and M. B. T. Knudsen.
Optimal induced universal graphs and adjacency labeling for trees. \arxiv{1504.02306}.
\bibitem{dual} L. M. Cabrer, B. Freisberg, G. Metcalfe and H. A. Priestley.
Checking admissibility using natural dualities. \arxiv{1801.02046}.
\bibitem{chen} H. Chen. Existentially restricted quantified constraint satisfaction. \arxiv{cs/0506059}.
\bibitem{cover} T. B. Idalino and L. Moura.
\href{https://doi.org/10.1007/s10878-026-01429-0}{Cover-free families on hypergraphs and combinatorial group testing}. J. Comb. Optim. 51 (2026), article 55.
\bibitem{hazard} C. Ikenmeyer, B. Komarath, C. Lenzen, V. Lysikov, A. Mokhov and K. Sreenivasaiah. On the complexity of hazard-free circuits. \arxiv{1711.01904}.
\bibitem{jukna} S. Jukna and A. S. Kulikov.
\href{https://doi.org/10.1016/j.disc.2008.09.036}{On covering graphs by complete bipartite subgraphs}. Discrete Math. 309 (2009), 3399--3403.
\bibitem{agg} L. Kirousis, P. G. Kolaitis and J. Livieratos. On the computational complexity of non-dictatorial aggregation. \arxiv{1711.01574}.
\bibitem{macula} A. J. Macula.
\href{https://doi.org/10.1016/S0166-218X(97)80002-9}{Error-correcting nonadaptive group testing with $d^e$-disjunct matrices}. Discrete Appl. Math. 80 (1997), 217--222.
\bibitem{logic} L. Pezzullo. Interderivability and computational complexity in three-valued logics. \href{https://hexagonmath.org/2612.06210v1}{Hexagon 2612.06210v1} (2026).
\bibitem{fib} L. Pezzullo. Fibonacci and Lucas bounds for minimal conflicts in substitution profiles. \href{https://hexagonmath.org/2612.06212v1}{Hexagon 2612.06212v1} (2026).
\bibitem{stability} L. Pezzullo. Stability and cost spectra of minimal substitution conflicts. \href{https://hexagonmath.org/2612.06213v1}{Hexagon 2612.06213v1} (2026).
\bibitem{arc} D. Rorabaugh, C. Tardif, D. Wehlau and I. Zaguia. Iterated arc graphs. \arxiv{1610.01259}.
\end{thebibliography}
\end{document}